\documentclass[acmsmall,nonacm]{acmart}
\usepackage{tikz}
\hypersetup{hidelinks}

\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\{0,1\}}
\newcommand{\loc}{\mathsf{loc}}
\newcommand{\view}{\mathsf{View}}
\newcommand{\simu}{\mathsf{Sim}}
\newcommand{\TV}{\mathrm{d}_{\mathrm{TV}}}
\newcommand{\Gneighbors}{N_G}
\newcommand{\eval}{\operatorname{ev}}

\begin{document}
\title[Coalition Thresholds for Graph Colorability]{The Exact Coalition Threshold for Perfect Distributed Zero-Knowledge Proofs of Graph Colorability}
\author{Yuankai Guo}
\email{guoyk6@alumni.sysu.edu.cn}

\begin{abstract}
We determine the largest coalition whose joint view can be simulated perfectly in a distributed proof of $q$-colorability. The prover privately certifies each vertex before an independent shared challenge. Neighbors then exchange simultaneous messages once. For every fixed $q\ge3$, the exact threshold is $q$. Our protocol uses polynomial resources and fixed-length strings of independent fair bits. We show that deleting all edges internal to any $q$ vertices leaves every minimal obstruction to $q$-colorability connected. Conversely, we construct two colorable graphs with identical local inputs at $q+1$ boundary vertices. In every perfectly complete protocol with soundness error below one, the joint certificate distributions on this boundary have disjoint supports. A second construction uses exact prime-field sampling and sends $O_q(\log n)$ bits per directed edge.
\end{abstract}

\maketitle

\section{Introduction}
Consider the path $a,b,c$ with either of the proper colorings $(0,1,0)$ and $(0,1,2)$. After a uniformly random permutation of the three colors, the ordered pair on either edge is uniform over the six pairs of distinct colors, whichever coloring we started with. Yet the two edges together reveal whether $a$ and $c$ have the same color. Privacy for a coalition therefore depends on the joint distribution of its members' observations.

Bick, Kol and Oshman introduced distributed zero knowledge over networks~\cite{bko}. Grilo, Paz and Perry~\cite[Sec.~1.4]{gpp} ask whether a distributed non-interactive proof of colorability can protect against coalitions of several nodes. We determine the largest coalition size under perfect joint simulation with polynomial resources. For three-colorability, a single protocol protects every set of three nodes, but no protocol can protect every set of four.

\paragraph*{The role of cuts.}
Suppose that the crossing edges of a cut have at most $q$ distinct endpoints in total. If each side is $q$-colorable, we can permute its colors so that the two boundary palettes are disjoint. Hence no such cut occurs in a minimal obstruction to $q$-colorability. This lets us omit a pad from every edge internal to a potential coalition and still check its copies for consistency across the obstruction. At $q+1$ boundary vertices, the two sides can force incompatible palettes. We exploit this by splicing certificates from two colorable graphs along their common boundary.

\paragraph*{Relation to prior work.}
The specialized three-coloring protocol of Grilo, Paz and Perry~\cite[Sec.~3]{gpp} has logarithmic certificates and messages for a single node. Their general construction protects arbitrary coalitions under computational indistinguishability in the random oracle model~\cite[Sec.~5]{gpp}. Our upper bound on coalition size uses total variation distance. Jauregui and Miyamoto~\cite[Def.~5]{jm} study interactive statistical zero knowledge with single-node simulation. Our pad placement uses the idea of replicated secret sharing~\cite[Def.~13]{rss}. Here the nodes must also check the consistency of the copies locally, even when the graph has cut vertices.

\section{Model and results}\label{sec:model}
Fix $q\ge3$. Let $G=(V,E)$ be a connected simple undirected graph, $n=|V|$. Identify vertices with distinct identifiers in $[N]=\{1,\ldots,N\}$, where $N\ge\max(n,q)$ is polynomially bounded in $n$ for fixed $q$. A smaller identifier universe can be padded. The parameters $q,n,N$ are public. Vertex $v$ knows $\loc_v=(v,\Gneighbors(v))$, with neighbors ordered by identifier. Write $\loc_S=(\loc_v)_{v\in S}$. This input gives all edges incident to $S$ and no further adjacency lists.

\paragraph*{One exchange.}
We follow the communication model of~\cite[Defs.~2.1--2.3]{gpp}. The prover privately sends each $v$ a finite certificate $\sigma_v$. Only then do the nodes learn the independent shared challenge $z$, which is hidden from the prover. Node $v$ sends each neighbor $u$ a private message $\gamma_{v\to u}$ determined by $\loc_v,\sigma_v,z,u$ and the public parameters. All nodes send before any node receives. Each node then decides locally.

\paragraph*{Completeness and soundness.}
On input $G$ and any proper coloring $w$, the honest prover samples the certificates independently of the choice of coalition. All nodes accept with probability one. For soundness, all verifiers follow the protocol. If $G$ admits no proper $q$-coloring, every fixed certificate assignment makes all nodes accept with probability at most $1/n$. Conditioning on the assignment gives the same bound for a randomized prover.

\paragraph*{Joint privacy.}
Following the joint input convention before Protocol~9 of~\cite{gpp}, for all $G,w$ as above and every fixed $S\subseteq V$ with $|S|\le k$, a single uniform simulator must satisfy
\begin{equation}\label{eq:view}
 \simu(q,n,N,\loc_S)\ \overset{\mathrm d}{=}\ \view_S(G,w)
 :=\bigl(z,(\sigma_v,(\gamma_{u\to v})_{u\in\Gneighbors(v)})_{v\in S}\bigr).
\end{equation}
Here $\sigma_v$ includes unused fields, and $\simu$ receives only the public parameters and the members' local inputs. The set $S$ may be disconnected. Its joint view determines all honest outgoing messages and decisions. To simulate a coalition that changes its outgoing messages, sample the honest view and run the coalition's strategy with its own coins, replacing the internal messages accordingly. Simultaneous transmission leaves the incoming messages from outside $S$ unchanged.

\begin{theorem}[Exact threshold]\label{thm:main}
Let $\kappa_q$ be the largest constant $k$ for which these guarantees hold at every size with polynomial certificate and message lengths and polynomial-time verification and simulation. Then
\[
                         \kappa_q=q \qquad(q\ge3).
\]
Given a coloring, the honest prover also runs in polynomial time. Fixed-length independent fair bits suffice. The impossibility for $q+1$ holds even for arbitrary finite lengths and any soundness error strictly below one.
\end{theorem}

\noindent Section~\ref{sec:upper} gives the upper bound. Sections~\ref{sec:labels} and~\ref{sec:protocol} construct the matching protocol. Table~\ref{tab:cost} summarizes the communication costs of this protocol and the one in Appendix~\ref{sec:packed}. We write $\ell=\lceil\log_2(n+1)\rceil$ and suppress constants depending on $q$ and the polynomial bound on $N$.
\begin{table}[htbp]
\caption{Communication costs for fixed $q$. With fair bits the packed version uses expected polynomial time for exact sampling.}\label{tab:cost}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Certificate at $v$ (bits) & Message per direction (bits)\\
\midrule
Basic & $O_q((1+\deg v)nN^q\ell)$ & $O_q(nN^q\ell)$\\
Packed, exact field sampling & $O_q((1+\deg v)N^q\ell)$ & $O_q(\ell)$\\
\bottomrule
\end{tabular}
\end{table}

\section{An obstruction to joint simulation}\label{sec:upper}
For a nontrivial cut $(A,\bar A)$ let $\partial_G A$ consist of all endpoints of crossing edges on both sides. We compare the joint distributions of the certificates on this boundary before the challenge is drawn.

\begin{lemma}[Splicing]\label{lem:splice}
Let $G_1,G_2$ be yes-instances on the same labeled vertices with the same cut, crossing edges and public parameters. Suppose $\loc_S$ agrees for $S=\partial_{G_1}A=\partial_{G_2}A$. Combine the induced graph on $A$ from $G_1$, the induced graph on $\bar A$ from $G_2$, and the common crossing edges to obtain a no-instance $G_*$. Let $P_i$ be the honest marginal law of $\sigma_S$ on $G_i$, with rejection probability at most $c_i$ for the full execution. If soundness error on $G_*$ is at most $s<1$, then
\begin{equation}\label{eq:overlap}
             (1-s)(1-\TV(P_1,P_2))\le c_1+c_2 .
\end{equation}
\end{lemma}
\begin{proof}
Couple the boundary certificates by matching mass $\min(P_1(x),P_2(x))$ at each string $x$ and coupling the remaining mass arbitrarily. Complete both assignments using their conditional distributions. The event $M$ of matching boundary certificates has probability $1-\TV(P_1,P_2)$. Draw the challenge independently of this coupling.

On $M$, give $G_*$ the first assignment on $A$ and the second on $\bar A$. Under the same challenge, each node in $A$ reproduces its execution on $G_1$. Internal sends agree by construction. Every incoming crossing message also agrees because its sender belongs to $S$, has matching input and certificate, and has yet to receive anything. The other side reproduces $G_2$ symmetrically. Conditional on any matched assignments, rejection on $G_*$ has probability at least $1-s$ and entails rejection on at least one of the two yes-instances. Integrating over $M$ and applying the union bound gives~\eqref{eq:overlap}.
\end{proof}

\subsection{A cut with exactly \texorpdfstring{$q+1$}{q+1} boundary vertices}
Construct four graphs $G_{ij}$ on $3q+1$ vertices. Each side has $q$ interior vertices $p_1,\ldots,p_q$, with separate copies on the two sides. The left side has $b=2$ boundary vertices and the right side has $b=q-1$. On either side the boundary vertices $x_1,\ldots,x_b$ are independent, and $x_t$ sees all its side's interior vertices except $p_t$. Join the two boundaries by all possible crossing edges. The left and right interior graphs are controlled by $i$ and $j$ respectively. Switch value $1$ gives $K_q$, and value $0$ deletes just $p_1p_2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,inner/.style={circle,draw=black,fill=white,inner sep=1pt,minimum size=18pt,font=\small},bound/.style={inner,draw=black,fill=black!20,thick},line width=.65pt]
\foreach \side/\s/\nm in {L/-1/x,R/1/y}{
 \node[inner] (\side1) at (3.3*\s,1.04) {$p_1$};
 \node[inner] (\side2) at (3.3*\s,-1.04) {$p_2$};
 \node[inner] (\side3) at (4.75*\s,0) {$p_3$};
 \node[bound] (\side a) at (1.25*\s,1.04) {$\nm_2$};
 \node[bound] (\side b) at (1.25*\s,-1.04) {$\nm_1$};
 \draw (\side1)--(\side3)--(\side2) (\side1)--(\side a) (\side2)--(\side b);
 \draw (\side3) -- (\side b);
 \draw (\side3) -- (\side a);
 \draw[very thick,dashed] (\side1)--(\side2);
}
\foreach \a in {a,b}\foreach \b in {a,b}\draw (L\a)--(R\b);
\node[font=\small\itshape] at (-3.65,-1.63) {switch $i$};
\node[font=\small\itshape] at (3.65,-1.63) {switch $j$};
\node[font=\small] at (0,-1.63) {boundary $S$};
\end{tikzpicture}
\caption{The four graphs for $q=3$. Dashed edges are present exactly when the respective switch is on. Neither switch changes the neighbor list of any shaded vertex. Interior names are local to a side.}\label{fig:cut}
\Description{Two triples of interior vertices flank four shaded boundary vertices. The two pairs of boundary vertices form a complete bipartite graph. On each side a dashed edge joins the first two interior vertices.}
\end{figure}

With the switch on, $x_t$ must use the color of $p_t$, so the boundary uses $b$ distinct colors. With the switch off, assign $p_1,p_2$ the same color and the remaining interior vertices distinct fresh colors. All boundary vertices can use the one unused color. Since opposite boundary palettes must be disjoint, $G_{10}$ and $G_{01}$ are colorable by renaming colors on one side. Their palette requirements are $2+1\le q$ and $1+(q-1)=q$. In $G_{11}$ the requirement is $2+(q-1)=q+1$, which is impossible.

\begin{corollary}\label{cor:upper}
For every $n\ge3q+1$ there are two $q$-colorable graphs on $n$ vertices with identical local inputs on a set of $q+1$ vertices. For every perfectly complete protocol with soundness error below one, the joint certificate distributions on this set have disjoint supports. In particular $\kappa_q\le q$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:splice} to $G_{10},G_{01}$ and their splice $G_{11}$, with $c_1=c_2=0$. A common simulator would give equal certificate marginals by projection of~\eqref{eq:view}. For larger sizes attach an identical pendant path at the same interior vertex in all graphs. This preserves the inputs on the boundary and extends every proper coloring.
\end{proof}
\begin{samepage}
If one simulator approximates both joint views within total variation $\epsilon$, projecting to certificates and using the triangle inequality gives $\TV(P_1,P_2)\le2\epsilon$. Hence
\[
             \epsilon\ \ge\ \frac12\left(1-\frac{c_1+c_2}{1-s}\right).
\]
In particular perfect completeness forces error at least $1/2$ on one of the graphs.
\end{samepage}

\section{Locally checked edge labels}\label{sec:labels}
For $T\subseteq[N]$ write $E_G(T)=\{f\in E:f\subseteq T\}$. We assign a binary label to each undirected edge and a predicate to each vertex. The predicate reads the labels of all incident edges. The protocol in Section~\ref{sec:protocol} gives each endpoint a share of the label, so a coalition $S$ can reconstruct the labels on $E_G(S)$. We show how to sample these labels jointly from $\loc_S$.

\begin{lemma}[Boundary of a minimal obstruction]\label{lem:cut}
Let $F$ be inclusion-minimal among subgraphs that are not $q$-colorable. Then $\delta(F)\ge q$ and every nontrivial cut satisfies $|\partial_F A|\ge q+1$. Consequently $F-E_F(T)$ is connected for all $|T|\le q$.
\end{lemma}
\begin{proof}
If a vertex had degree below $q$, a coloring after its deletion could be extended to it. For a nontrivial cut, color the two induced sides by minimality. Suppose their boundary vertices use $a$ and $b$ colors respectively. If $a+b\le q$, a permutation of the second coloring places its boundary colors outside the first boundary palette. This gives a proper coloring of $F$. Thus $|\partial_F A|\ge a+b\ge q+1$. If deleting $E_F(T)$ disconnected $F$, a component would define a cut in $F$ whose crossing endpoints all lie in $T$.
\end{proof}

The cut bound is tight. Take any minimal obstruction inside $G_{11}$ of Section~\ref{sec:upper}. Both sides separately admit colorings, so the obstruction meets both sides. The inherited cut uses at most the original $q+1$ boundary vertices. Lemma~\ref{lem:cut} forces equality.

\subsection{The label distribution}
Let $h=\lceil\log_2 q\rceil$ and $d=2h$. Encode colors $0,\ldots,q-1$ in $h$ bits. For a fixed proper coloring let $w_f$ be the concatenated endpoint colors in increasing identifier order. Use the public index set
\[
 \mathcal I=\{(e,T):T\in\tbinom{[N]}q,\ e\in\tbinom T2\}.
\]
Sample independent uniform $R_{e,T}\in\bits^d$ for all indices, including pairs absent from the graph. Each actual edge $f$ has a ciphertext and a slot for every index:
\begin{equation}\label{eq:labels}
 D_f=w_f\oplus\bigoplus_{T\supseteq f,\ |T|=q}R_{f,T},
 \qquad L_f(e,T)=
 \begin{cases}R_{e,T}& f\nsubseteq T,\\0^d& f\subseteq T.\end{cases}
\end{equation}
The order is public and the width is $B=d(1+\binom Nq\binom q2)$. A slot with $f\subseteq T$ is ignored. Using all identifier pairs conceals which other pairs are edges.

\begin{lemma}\label{lem:projection}
For $|S|\le q$, the joint law of the labels on $E_G(S)$ can be sampled exactly from the public parameters and $\loc_S$.
\end{lemma}
\begin{proof}
Choose a $q$-set $T_0$ containing $S$, allowing unused identifiers. Condition on the coloring and all pads except $R_{f,T_0}$ for $f\in E_G(S)$. None of these omitted pads has a copy on any internal edge. Each occurs in exactly one internal ciphertext. The ciphertexts are therefore conditionally independent uniform words. Sample one uniform word per distinct visible pad index, copy it wherever required, fill ignored slots with zeros and sample independent uniform ciphertexts. The choice of $T_0$ is only for the proof.
\end{proof}

When $q=3$ and $S$ spans a triangle, the three ciphertexts have distinct hidden pads $R_{f,S}$, one for each edge $f$. If the same pad masked all three words, it would cancel in the XOR of any two ciphertexts.

\subsection{Local consistency}
At every $v$ and every $(e,T)$, compare the copies on all incident edges $f\nsubseteq T$ to the first such copy in identifier order. Zero or one available copy requires no comparison. Vertices of degree below $q$ stop after these checks.

When $\deg v\ge q$, at least one copy exists for each index, since $\{v\}\cup\Gneighbors(v)$ has more than $q$ vertices. Denote the first copy by $R^v_{e,T}$. For every incident edge $e$, compute
\[
                    w_e^v=D_e\oplus\bigoplus_{T\supseteq e,\ |T|=q}R^v_{e,T}.
\]
Require two valid distinct colors and require that the color of $v$ agree across all incident edges. The position of $v$ in each pair is determined by the identifiers.

\begin{proposition}\label{prop:representation}
There exists a simultaneous satisfying assignment of the edge labels exactly when $G$ is $q$-colorable.
\end{proposition}
\begin{proof}
The labels in~\eqref{eq:labels} satisfy all predicates. Conversely, suppose arbitrary labels pass on a graph containing a minimal obstruction $F$. Fix $(e,T)$. Every edge of $F-E_F(T)$ carries a copy in this slot. Consecutive edges agree at their common vertex. By Lemma~\ref{lem:cut} this residual graph is connected and spans all vertices of $F$, of which there are at least $q+1$. Thus all its copies agree. Even a first copy taken from outside $F$ agrees by the comparison at its incident vertex in $F$.

Applying this argument to each index, the two endpoints of every edge in $F$ decode the same ordered word. Every vertex of $F$ performs the color checks since its degree in $G$ is at least $q$. Its common own color now gives a proper coloring of $F$, a contradiction.
\end{proof}
The copies of a pad may disagree across components of $G-E_G(T)$. The proof uses only their agreement on the connected subgraph $F-E_F(T)$.

\section{From edge labels to one exchange}\label{sec:protocol}
An edge crossing from $S$ to its complement presents the main difficulty. Its endpoint in $S$ must check the label, yet Lemma~\ref{lem:projection} supplies the simulator with labels only for internal edges. We split each bit between its endpoints and verify the predicates at a shared random evaluation point.

\subsection{Local equations}
Let $K=\F_Q$, where $Q$ is the smallest power of two at least $2nd+2$. A public representation can be found in polynomial time by enumerating monic binary polynomials of degree $\log_2 Q$ and testing divisibility by monic polynomials of positive degree at most half that degree. Both enumeration sizes are polynomial in $Q$.

In characteristic two, decoding uses addition on bits. Copy comparisons and equality of own colors are linear. For each forbidden $d$-bit word $b$ encoding an invalid or equal pair, impose on the decoded coordinates $x$ the equation
\begin{equation}\label{eq:forbidden}
                  \prod_{i:b_i=1} x_i\prod_{i:b_i=0}(1-x_i)=0 .
\end{equation}
On Boolean inputs the left side indicates precisely the word $b$. Use a public number
\[
                      J=n(2B+2^d+d)
\]
of equation slots at every vertex, padding with zeros. Indeed, each incident edge accounts for at most $B$ bit comparisons, $2^d$ forbidden patterns and $h$ own-color comparisons. The equations have total degree at most $d$. Their order depends only on local inputs. A sender can supply masks for all slots without knowing the recipient's equations.

\subsection{Certificate generation and verification}
Write $\lambda_{f,i}$ for bit $i$ of the full label on $f=\{u,v\}$. Split it as $b_{u,f,i}+b_{v,f,i}=\lambda_{f,i}$ by drawing one uniform bit and determining the other. Make these choices independently over edges and bits. Give each endpoint its own line
\[
             A_{v,f,i}(X)=b_{v,f,i}+\rho_{v,f,i}X ,
             \qquad \rho_{v,f,i}\ \text{uniform in } K,
\]
with independent slopes. Substitute $A_{u,f,i}+A_{v,f,i}$ for each occurrence of the label bit in equation $j$ at $v$. The resulting polynomial $P_{v,j}$ has degree at most $d$ and has the original left side as constant term. Hence $X\mid P_{v,j}$ in an honest execution.

For each directed edge $u\to v$ and each $j$, choose an independent uniform polynomial $H_{u\to v,j}\in K[X]_{<d}$. Give $v$ the following certificate:
\begin{enumerate}
\item its own lines for all incident edges,
\item all its outgoing masks $H_{v\to u,j}$,
\item the $J$ polynomials
\begin{equation}\label{eq:C}
 C_{v,j}(X)=P_{v,j}(X)/X-\sum_{u\in\Gneighbors(v)} H_{u\to v,j}(X).
\end{equation}
\end{enumerate}
Coefficients use canonical fixed-width encodings. Require bit constants for all lines and degree below $d$ for every mask and $C_{v,j}$. A malformed certificate causes local rejection and fixed default sends. Each stored line is used consistently both locally and in the outgoing message.

Choose $z$ uniformly from a public subset of $K^\times$ of size $Q/2$. On $f=\{u,v\}$, node $u$ sends the $B$ values $A_{u,f,i}(z)$ and $J$ values $H_{u\to v,j}(z)$ to $v$. With the received values and its own lines, $v$ evaluates its equations at $z$ and checks for every $j$ that
\begin{equation}\label{eq:test}
 P_{v,j}(z)=z\left(C_{v,j}(z)+\sum_{u\in\Gneighbors(v)}H_{u\to v,j}(z)\right).
\end{equation}

\begin{lemma}\label{lem:sound}
The protocol has perfect completeness. On a no-instance, for any fixed certificates, some fixed node rejects with probability at least $1-2d/Q>1-1/n$.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:C} gives completeness. A malformed certificate causes rejection. Otherwise the line constants define a common bit string on each edge. By Proposition~\ref{prop:representation} some fixed $(v,j)$ has $P_{v,j}(0)\ne0$. The two sides of~\eqref{eq:test}, viewed as polynomials in $X$, differ by a polynomial of degree at most $d$ with nonzero constant term. At most $d$ of the $Q/2$ challenges are roots.
\end{proof}

\subsection{Perfect joint simulation}
An edge is internal to $S$ if both endpoints lie in $S$, and a boundary edge if just one does. Call a member closed if all its neighbors lie in $S$.

\begin{lemma}\label{lem:sim}
The protocol satisfies~\eqref{eq:view} for every $|S|\le q$.
\end{lemma}
\begin{proof}
On input $\loc_S$ and the public parameters, the simulator samples the view as follows.
\begin{enumerate}
\item Draw $z$ as in the protocol. Independently sample internal labels by Lemma~\ref{lem:projection}. Split their bits honestly. On each boundary edge draw independent uniform bits for the member's shares.
\item Draw member slopes and outgoing masks as prescribed. Compute internal messages. For each incoming message from outside $S$, draw an independent uniform vector in $K^{B+J}$.
\item At closed members use~\eqref{eq:C} directly. Elsewhere solve~\eqref{eq:test} for $C_{v,j}(z)$. For each such $(v,j)$ independently, sample the coefficients of $X,\ldots,X^{d-1}$ uniformly and solve for the constant term.
\end{enumerate}
Lemma~\ref{lem:projection} gives the correct joint law of the internal labels. Conditional on all labels, the members' shares on boundary edges are independent uniform bits, also independent of the internal splits.

Fix $z$, the labels, all bit shares and the members' slopes and outgoing masks. Each outside line evaluation $b+\rho z$ is uniform because $z\ne0$ and $\rho$ is uniform. The incoming evaluations of lines and masks from outside $S$ use independent randomness even for messages from the same sender.

Conditioning also on these evaluations fixes all incident lines and thus every $P_{v,j}$ for $v\in S$. Each outside mask remains independently uniform on a translate of
\[
      \ker(\eval_z)=\{H\in K[X]_{<d}:H(z)=0\},
             \qquad \dim_K\ker(\eval_z)=d-1 .
\]
For each nonclosed $v$ and each $j$, one such mask makes $C_{v,j}$ uniform on the translate specified by~\eqref{eq:test}. Distinct pairs $(v,j)$ use disjoint masks. At closed members every term in~\eqref{eq:C} is known. The conditional law of the entire family $(C_{v,j})_{v\in S,\,j\le J}$ thus depends only on the simulated data. Averaging over the hidden quantities gives~\eqref{eq:view}.
\end{proof}

\paragraph*{Probability of a joint view.}
Let $t,b$ count internal and boundary edges, $a$ count nonclosed members, and $r$ count distinct pad indices visible on internal edges. Put $m=2t+b$. Every feasible view $\tau$ has probability
\begin{equation}\label{eq:mass}
 \Pr[\view_S=\tau]=
 \frac{2}{Q}\,2^{-d(r+t)-B(t+b)}
 Q^{-(B+dJ)m-(B+J)b-(d-1)Ja}.
\end{equation}
The two endpoint constants recover each internal label, so each distinct visible pad and each internal ciphertext contributes $d$ independent bits. Each edge incident to $S$ contributes one free share per bit. The three terms in the exponent of $Q$ count, respectively, member slopes and outgoing mask coefficients, incoming evaluations from outside $S$, and free coefficients of the $C$ polynomials at nonclosed members. The view determines all these choices.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:upper} and Lemmas~\ref{lem:sound} and~\ref{lem:sim} give the two bounds. Each message contains $B+J$ field elements. Vertex $v$ holds $\deg(v)B$ lines, $\deg(v)J$ outgoing masks and $J$ more polynomials. The first row of Table~\ref{tab:cost} follows from $B=O_q(N^q)$, $J=O_q(nN^q)$ and $\log Q=O_q(\ell)$. For fixed $q$, all lists and polynomial operations have polynomial size. All samples, including the simulator's conditional draws, use fixed-length strings of fair bits.
\end{proof}

\section{Further questions}
How does the threshold change with a second round of communication? In Lemma~\ref{lem:splice}, the boundary inputs and certificates determine all crossing messages for a fixed challenge. In a second round a boundary node could relay information from the interior. One can also vary the initial information. For $q\ge4$ the third boundary vertex on the right in $G_{ij}$ sees both $p_1$ and $p_2$ as neighbors. Knowing the graph induced by its neighbors would reveal the right switch.

For the one-round model, how short can the certificates be if the protocol protects $q$ nodes and sends $O_q(\log n)$ bits per directed edge? The construction in Appendix~\ref{sec:packed} achieves this message length but still allocates slots for every $q$-set of identifiers. Can one also achieve its communication bounds with perfect simulation and a fixed budget of fair bits?

\appendix
\section{Logarithmic messages per directed edge}\label{sec:packed}
\begin{theorem}\label{thm:packed}
With exact uniform prime-field sampling, the same completeness, soundness and joint privacy for $q$ members can be attained with $O_q(\ell)$ bits per directed message and $O_q((1+\deg v)N^q\ell)$ bits per certificate at $v$. With fair bits, exact sampling takes expected polynomial time.
\end{theorem}
We check the labels on a grid using $O_q(1)$ polynomial identities. To verify each prefix, a node needs two consecutive evaluations of an auxiliary column. The simulator must generate the visible shares of this column even when the target's degree is unknown.

\subsection{Grid and columns}
In public order, allocate one block to each unordered identifier pair $e$. Its first row holds a ciphertext, followed by one row for each $(e,T)\in\mathcal I$. Put
\[
 L=\binom N2+\binom Nq\binom q2,\qquad
 D=(12+2d)(L+1),\qquad M=L+2+nD+dn+1.
\]
Choose the first prime $p>M$. By Bertrand's postulate $p<2M$, so enumeration and trial division take polynomial time. Work in $\F_p$ with grid $[L]$ and $Z(X)=\prod_{t=1}^L(X-t)$. Write $[g]$ for the unique degree-below-$L$ interpolant of grid data $g$. All row indicators below are interpolated separately. Polynomial products are taken in $\F_p[X]$ without reduction modulo $Z$.

For each edge $f$, lay out $d$ binary columns. Put $D_f$ on its own first row and the valid copies from~\eqref{eq:labels} in their pad rows, filling every unused position with zero. Split each bit by XOR. Each endpoint stores its own $L$ bits per column and an independent uniform $r\in\F_p$. For a share column $g$ it forms $A=[g]+rZ$. For the two endpoint polynomials $A,A'$ use
\[
                 Y_{f,i}=A+A'-2AA' \qquad(1\le i\le d).
\]
This has degree at most $2L$ and is the XOR at all grid positions. Even dishonest bit shares define common Boolean edge data there.

Each target $v$ of degree at least $q$ has $d$ auxiliary prefix columns $U_i$ and $h$ own-color columns $V_i$. On a block for an incident edge the prefix starts with its ciphertext and incorporates one pad per subsequent row by XOR. On other blocks it is zero. Each $V_i$ is the corresponding bit of the target's color throughout the grid. Low-degree targets use zero grid data for all auxiliary columns. A column with prescribed grid data $g$ is represented by a sum of polynomials of degree at most $L+1$, as specified below.

\subsection{The polynomial equations}
At a fixed vertex $v$, let $I_f$ indicate the pad rows $(e,T)$ for which incident edge $f$ satisfies $f\nsubseteq T$. Let $J_f$ indicate that $f$ is first among those edges at that row. All indicators are zero when there is no eligible edge. Define
\[
 R_i=\sum_{f\ni v}J_fY_{f,i},\qquad
 P_{\rm copy}=\sum_{f\ni v} I_f\sum_{i=1}^d (Y_{f,i}-R_i)^2 .
\]
Require $P_{\rm copy}$ to vanish on the grid. Its value there is an integer between zero and $dn<p$, so this enforces every required equality. This check includes low-degree vertices.

Vertices of degree at least $q$ also impose the following identities. For a condition on the row index, multiply the corresponding equation by the interpolant of its indicator. Use a separate equation slot for each coordinate and condition.
\begin{enumerate}
\item Require $x(x-1)=0$ for every auxiliary column $x$. For $t>1$ require $V_i(t)=V_i(t-1)$. On nonincident blocks require $U_i(t)=0$.
\item Let $F_f$ indicate the first row of the block of incident edge $f$. Require
\[
       \left(\sum_{f\ni v}F_f\right)U_i-\sum_{f\ni v}F_fY_{f,i}=0 .
\]
On pad rows of incident blocks impose
\[
 U_i(X)-U_i(X-1)-R_i(X)+2U_i(X-1)R_i(X)=0 .
\]
Each prefix starts afresh. Its last row gives the decoded word.
\item On last rows of incident blocks check~\eqref{eq:forbidden} on $U$ for every forbidden word in the original coordinate order. On last rows where $v$ is the smaller endpoint require $U_i=V_i$ for $1\le i\le h$. Where it is larger require $U_{h+i}=V_i$.
\end{enumerate}
All indicators use only $\loc_v$ and public indices. Low-degree vertices set inactive equations to the zero polynomial. The list has $J'=O_q(1)$ slots, common to all nodes. The $R_i$ have degree below $3L$, the copy equation below $7L$, and the indicated prefix recurrence at most $5L+1$. Each indicated forbidden pattern has degree at most $d(L+1)+L$. The remaining equations also have degree at most $D$.

\subsection{Shares, certificates and messages}
For each target $v$ and auxiliary column with grid data $g$, independently choose uniform $\alpha,\beta\in\F_p$ and form
\[
       W=[g]+Z(\alpha+\beta X)
        =\sum_{u\in\Gneighbors(v)\cup\{v\}} W_{u\to v}.
\]
Split uniformly in the additive space $\F_p[X]_{\le L+1}$ by picking all but one share independently uniformly and solving for the remaining share. Node $u$ holds $W_{u\to v}$, including when $u=v$. In the equations use $W$ as that auxiliary column. Write $P_{v,j}$ for the resulting left sides. In an honest execution $Z\mid P_{v,j}$. Draw fresh independent uniform $H_{u\to v,j}\in\F_p[X]_{\le D-L}$ for each directed edge and slot, and set
\[
              C_{v,j}=P_{v,j}/Z-\sum_{u\in\Gneighbors(v)} H_{u\to v,j}.
\]
\begin{samepage}
The entire certificate at $u$ has the following fixed format. Each polynomial is stored by its coefficients up to the stated bound.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Field & Multiplicity & Data per entry\\
\midrule
Edge share & $d\deg u$ & $L$ bits and one field element\\
$W_{u\to v}$ & $(d+h)(1+\deg u)$ & Degree at most $L+1$\\
$H_{u\to v,j}$ & $J'\deg u$ & Degree at most $D-L$\\
$C_{u,j}$ & $J'$ & Degree at most $D-L$\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
Reject malformed encodings with default sends. All uses of one column, including shifted evaluations, use its single stored representation. A sender's fields for one neighbor have fixed size regardless of that neighbor's degree.

Draw $z$ uniformly with $z,z-1\notin[L]$. From $u$ to $v$ send the $d$ edge share evaluations $A(z)$, both $W_{u\to v}(z),W_{u\to v}(z-1)$ for each auxiliary column and all $H_{u\to v,j}(z)$. Adding its own shares, $v$ can evaluate all left sides. It checks
\begin{equation}\label{eq:packed}
       P_{v,j}(z)= Z(z)\left(C_{v,j}(z)+\sum_{u\in\Gneighbors(v)}H_{u\to v,j}(z)\right)
       \qquad(1\le j\le J').
\end{equation}
Completeness follows by construction. If every equation vanished throughout the grid, copy equality and the prefix recurrence would yield satisfying labels for Proposition~\ref{prop:representation}, with the constant own-color columns enforcing consistency. On a no-instance one fixed equation therefore fails at a grid point. Its difference in~\eqref{eq:packed} is a nonzero polynomial of degree at most $D$. The challenge set excludes exactly $[L+1]$, giving soundness error at most $D/(p-L-1)<1/n$.

\subsection{Simulating two evaluations}
\begin{proof}[Proof of Theorem~\ref{thm:packed}]
Sample $z$ from the challenge set. Use Lemma~\ref{lem:projection} to generate internal labels, inserting the extra zero rows. Split internal bits honestly and draw independent member shares on boundary edges. Sample member edge randomizers and outgoing masks as prescribed. Since $Z(z)\ne0$, the incoming edge share evaluations from outside $S$ are independent and uniform. For each auxiliary column, the simulator samples shares and evaluations according to the location of its target.

\paragraph*{Target outside the coalition.}
The target retains its own share, so the coalition holds a strict subset of the shares. Even for a fixed sum, uniform additive splitting makes these shares independent and uniform. The simulator samples them directly. All messages carrying evaluations for this target go outside $S$.

\paragraph*{Member with an outside neighbor.}
First generate the visible shares independently by the same strict-subset property. Fix these shares and the underlying grid data. The total polynomial still has uniform independent $\alpha,\beta$. Its pair of evaluations is uniform in $\F_p^2$, since the determinant of the map on the two coefficients is
\[
          \det\begin{pmatrix}
          Z(z)& zZ(z)\\ Z(z-1)&(z-1)Z(z-1)
          \end{pmatrix}=-Z(z)Z(z-1)\ne0 .
\]
Subtracting the visible evaluations gives a uniform pair for the sum of the missing shares. Conditional on the sum polynomial, all but one missing share can be chosen freely, and evaluation at two distinct points is surjective. Thus their evaluation pairs are independent uniform and independent of the sum pair. Subtracting these pairs to obtain the last pair is a bijection on the full tuple. Sample all missing pairs independently uniformly.

\paragraph*{Closed member.}
Here $\deg v\le |S|-1<q$. All auxiliary grid data are zero by convention. Draw the total and all shares honestly. The coalition knows every share needed to compute both evaluations.

Conditional on the grid data, the choices for distinct targets and columns are independent. In each case the distribution of the visible shares and evaluations depends only on grid values known to the simulator. Compute internal messages from the members' edge polynomials, shares and masks, and sample the external incoming mask evaluations independently and uniformly. At a closed member, compute the quotient and subtract all incoming masks. Elsewhere, solve~\eqref{eq:packed} for $C_{v,j}(z)$ and sample $C_{v,j}$ uniformly among polynomials of degree at most $D-L$ with this value. Conditional on the edge and auxiliary polynomials and all incoming evaluations, the outside masks remain independent and uniform on their respective evaluation fibers. As in Lemma~\ref{lem:sim}, disjoint sets of masks give the joint law of the certificates.

There are $d+2(d+h)+J'$ field elements per direction. Since $D=O_q(L)$ and $\log p=O_q(\ell)$, the certificate table gives the stated bit bound. Exact uniform samples can be drawn with fair bits by rejection from the next power of two, taking fewer than two trials in expectation per sample.
\end{proof}

\begin{samepage}
\paragraph*{Why the target keeps a share.}
Suppose only neighbors held shares. In the four-node star with center $1$ and leaves $2,3,4$, node $1$ would hold the entire auxiliary column for target $2$, with first grid value zero. Add edge $23$. The center's input is unchanged, yet its share for $2$ would now have a uniform first grid value. Both graphs are $q$-colorable. Retaining a self-share prevents this dependence on an unseen neighbor list.

\end{samepage}
\end{document}